\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,enumitem,booktabs,longtable}
\usepackage[round,authoryear]{natbib}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Embeddings into quasi-filtered mono-categories need uniform bounds: sharp cycle lengths for the theorem of Ad\'amek, Koubek and Reiterman}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\hypersetup{pdftitle={Embeddings into quasi-filtered mono-categories need uniform bounds: sharp cycle lengths for the theorem of Adamek, Koubek and Reiterman},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A small category of monomorphisms embeds fully in a quasi-filtered
category of monomorphisms exactly when each fixed cyclic zigzag
has bounded moving walks uniformly over the sources. Separate
bounds, as in the Embedding Theorem of Ad\'amek, Koubek and
Reiterman, do not suffice even for a countable category with finite
morphism sets. For a parallel pair with maximum moving length
$L\geq1$, the shortest quasi-filter attainable in an embedding
has length between $2L+1$ and $4L-1$. Both bounds are sharp for
every $L$, even among finite categories. Three objects suffice
for the upper extreme. The lower bound holds for every faithful
functor to such a target. A single full embedding provides the
upper bounds for all pairs simultaneously and can preserve
finiteness of the individual morphism sets.
\end{abstract}

\section{Uniformity and the length of a witness}

A bound on each individual relation in the embedding criterion
of Ad\'amek, Koubek and Reiterman is insufficient. The same bound
must work for every source of a walk with the specified zigzag.
The difference already appears in a category with no composite of
three nonidentity arrows. With the uniform bound the embedding
exists, and for each pair we can ask how long a cycle is needed
to witness quasi-filteredness in the enlarged category.

There are two sharp answers. A moving walk of length \(L\geq1\)
forces a cycle of length at least \(2L+1\). If this walk is
longest, \(4L-1\) always suffices. Both extremes occur for finite
categories. A third arrow, alongside the pair under study, can
force the longer cycle. The target must also provide witnesses
for pairs involving that arrow.

\paragraph{Method and sources.}
The criterion and its obstruction are stated on
p.~\pageref{thm-col-AKR-uniform}. The proof of necessity in
\citet[B.2, pp.~373--375]{AKR} already gives uniformity. Rotating
the starting link sharpens the bound (p.~\pageref{lem-akr-one-turn}).
Two lists of overlapping windows then give a shorter construction
for the extension method of B.7--B.9
(p.~\pageref{lem-akr-lists}). The point is to prescribe one
displacement for each intersection of two windows. The final
argument shows that sufficiently short cycles force two distinct
displacements between the same two maps
(p.~\pageref{lem-akr-two-cuts}). The original proof uses window
formulas on pp.~377--378. In B.5(c),(d) the two mixed differences
\(x-y\) obtained from (5)--(6) are \(4k-i-j\) and \(4k+1-i-j\),
respectively. We work directly with positions in the two lists.

\section{Which mono-categories admit the embedding?}
\label{sec-col-AKR-embedding}

A \emph{mono-category} is a category in which every morphism is monic.
We use the cycle formulation of Ad\'amek and Reiterman's definition
\citep{AR75} given in \citet[A.2, pp.~368--369]{AKR}.
A \emph{quasi-filter} of length \(q\geq1\)
for \(f_1,f_2:E\to X\) consists of \(\alpha_i:X\to Z\) and
\(a_i,b_i\in\{1,2\}\), indexed cyclically modulo \(q\), with
\begin{equation}\label{eq-akr-cycle}
 \alpha_i f_{a_i}=\alpha_{i+1}f_{b_i},
 \qquad \sum_{i=0}^{q-1}(a_i-b_i)=1 .
\end{equation}
Reversing a cycle changes the sign, so this allows the same witnesses
as the convention with either sign. Repetitions count towards \(q\).
A nonempty category is \emph{quasi-filtered} if any two objects have a
common successor and every parallel pair has a quasi-filter.
In the presence of commuting squares this cycle condition is equivalent
to requiring that each parallel pair can be equalized by a morphism in
the integral affinization.
\citet[\S2, conditions I, IV and V and Lemma~2.1, pp.~291--293]{IM76}
prove the equivalence by using squares to concatenate cycles, as recalled
in \citet[A.4, p.~370]{AKR}. A later proof appears in
\citet[Appendix~A.1, p.~20]{TotalAI}.

A cyclic zigzag \(\Delta\) at \(X=X_0=X_m\) consists of spans
\[
 X_i\xleftarrow{u_i} Y_i\xrightarrow{v_i} X_{i+1}
 \qquad(0\leq i<m).
\]
For a source \(A\), each span transports arrows \(A\to X_i\) to
arrows \(A\to X_{i+1}\) by \(u_ip\mapsto v_ip\) wherever defined.
Monicity makes this a partial bijection. Compose the transports
\emph{before} removing the diagonal. Write \(R_\Delta(A,X)\) for the
graph of the composite with all fixed points removed, as in
\citet[B.1, p.~372]{AKR}. Thus one edge is one complete circuit
that changes its input. Walk length counts edges and allows repetitions.

\begin{theorem}[Uniform embedding criterion]\label{thm-col-AKR-uniform}
For a small mono-category \(D\) the following are equivalent.
\begin{enumerate}
\item \(D\) embeds fully in a quasi-filtered mono-category.
\item \(D\) admits a faithful functor to a quasi-filtered mono-category.
\item For each fixed cyclic zigzag \(\Delta\) at \(X\) there is a finite
bound on walk lengths in \(R_\Delta(A,X)\) valid for all \(A\) at once.
\end{enumerate}
The target in the first assertion can be taken small. If \(D\) has finite
morphism sets between each two objects, the target can retain this property.
\end{theorem}

The bound in the Embedding Theorem of \citet[B.1, pp.~372--373]{AKR}
is stated for each relation separately. The issue occurs in B.3, p.~375,
where the sum of representables replaces that family of relations by its
disjoint union. This quantifier correction leaves their examples on p.~384
intact. The category of A.5 and the starting category of C.1 have only
three and two objects, respectively, so separate bounds are already
uniform there. C.1 then iterates the concrete construction of B.9.
We require monicity of the target throughout, as in their
Embedding Theorem and B.2. Without this requirement even adjoining a
terminal object gives a full embedding in a filtered category.

\begin{proposition}[Failure of separate bounds]\label{prop-col-AKR-counterexample}
There is a countable mono-category with finite morphism sets between
each two objects in which every source-specific relation is bounded,
yet one parallel pair violates the uniform criterion.
\end{proposition}
\begin{proof}
Take \(X,Y,A_n\) for \(n\geq1\), and precisely the nonidentity arrows
\[
 f_1,f_2:Y\to X,\qquad
 p_i^n:A_n\to Y\ (0\leq i<n),\qquad
 r_i^n:A_n\to X\ (0\leq i\leq n).
\]
Set \(f_1p_i^n=r_i^n\) and \(f_2p_i^n=r_{i+1}^n\).
No three nonidentity arrows compose. Postcomposition by each \(f_j\)
is injective on each morphism set, and only an identity enters \(A_n\).

Any zigzag through some \(A_m\) transports through a set of size at
most one. After removing the diagonal there is at most one edge and
no walk of length two. For the remaining zigzags and source \(A_n\),
the indices identify \(f_1,f_2\) with translations by \(0,1\)
from \(\{0,\ldots,n-1\}\) into \(\{0,\ldots,n\}\).
Any composite of these maps and partial inverses is a partial
translation. Its moving walks are strictly monotone in a finite interval.
The source \(Y\) gives the same description with \(n=1\), and \(X\)
gives sets of size at most one. Yet \(r_0^n,\ldots,r_n^n\) is a walk
of length \(n\) for the same pair \((f_1,f_2)\) for every \(n\).
\end{proof}

\section{The cost of a quasi-filter}\label{sec-akr-cost}

For a parallel pair \(f=(f_1,f_2)\) in \(D\), let \(L(f)\) be the
supremum, over all sources, of the lengths of the moving walks for
the single span \(X\xleftarrow{f_1}E\xrightarrow{f_2}X\).
In particular \(L(f)=0\) precisely when \(f_1=f_2\), by testing
the identity of \(E\). Then a quasi-filter of length one suffices.

\begin{theorem}[Sharp lengths]\label{thm-akr-lengths}
Let \(D\) satisfy the uniform criterion. For \(1\leq L=L(f)<\infty\),
the minimum length of a quasi-filter for the image of \(f\), over
all faithful functors into quasi-filtered mono-categories, lies in
\[
                         [\,2L+1,\ 4L-1\,].
\]
The same bounds hold if only full embeddings are allowed.
Both endpoints are attained for each \(L\) by finite categories,
for both choices of functor. Three objects suffice for the upper
endpoint, and this number is minimal for \(L\geq2\). A single full embedding realizes the upper bounds
simultaneously, in the sense of providing for every pair a
quasi-filter of length at most the indicated bound.
\end{theorem}

The lower bound counts how far one can move along a walk and still
return through the cycle. For the upper bound we construct two lists
whose consecutive windows have controlled intersections. Section~\ref{sec-akr-extrema}
shows why a short cycle can work for an isolated pair but can fail in
the presence of another pair.

\begin{lemma}[One turn of a cycle]\label{lem-akr-one-turn}
If the image of \(f\) under a faithful functor to a mono-category has
a quasi-filter of length \(q\), then every moving walk of length \(L\)
for \(f\) satisfies \(q\geq2L+1\).
\end{lemma}
\begin{proof}
The argument of \citet[B.2, pp.~373--374]{AKR} starts sufficiently
far from either end of the walk and gives \(L<2q\).
We choose where to start reading the cycle as well.

Work in the target, where the walk is still moving by faithfulness.
Write \(r_t=f_1p_t,\ r_{t+1}=f_2p_t\) for \(0\leq t<L\), omitting
the functor from the notation. Assume \(L\geq1\). Starting at any link,
put
\[
 e_0=0,\qquad e_{i+1}=e_i+b_i-a_i,\qquad d_i=a_i-1-e_i.
\]
Extend \(a_i,b_i\) periodically. For an integer \(s\) the \(i\)th
equality in \eqref{eq-akr-cycle}, evaluated on \(p_{s-d_i}\), gives
\begin{equation}\label{eq-akr-transport}
 \alpha_i r_{s+e_i}=\alpha_{i+1}r_{s+e_{i+1}}
 \qquad\text{if } d_i\leq s\leq d_i+L-1 .
\end{equation}
Thus a block of consecutive links can be followed whenever their
\(d_i\)'s have range at most \(L-1\). The differences
\[
              d_{i+1}-d_i=a_{i+1}-b_i\in\{-1,0,1\}
\]
sum to \(1\) in one turn. If there are \(D\) negative steps, there
are \(D+1\) positive ones. Rotate the cycle so that a positive step
lies between the last and first links. The list \(d_0,\ldots,d_{q-1}\)
now has only \(D\) rises and \(D\) falls, so its range is at most \(D\).
If \(D<L\), a common integer \(s\) exists for all links.
Since \(e_q=-1\), this gives \(\alpha_0 r_s=\alpha_0r_{s-1}\),
contradicting monicity. Hence \(q\geq2D+1\geq2L+1\).
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{thm-col-AKR-uniform}]
A full embedding is faithful. Under any faithful functor as in the
second assertion, we can work in its target. Each span has a
commuting square there. Indeed, send its two upper objects to a
common successor and apply \eqref{eq-akr-cycle} to the composites.
At least one link has \(a_i\ne b_i\), giving the square.

For a single span use Lemma~\ref{lem-akr-one-turn}. For \(m>1\),
follow the shortening of \citet[B.2, pp.~374--375]{AKR}.
Choose \(a:X_{m-1}\to Z,\ b:X\to Z\) with
\(au_{m-1}=bv_{m-1}\). Delete the last span, replace \(u_0\) by
\(bu_0\) and \(v_{m-2}\) by \(av_{m-2}\). The shortened zigzag is
cyclic at \(Z\). Every moving edge \(r\mapsto r'\) gives the moving
edge \(br\mapsto br'\), since \(b\) is monic. This works for every
source with the same square. Induction gives the required bound.
\end{proof}

\section{Adjoining the cycles}\label{sec-akr-adjoin}

For a category of sets and injections we use the analogous
\emph{point} transport, applying \(u_i(y)\mapsto v_i(y)\) to
points and again deleting fixed points only after composition.
Call the point condition boundedness of the moving walks for each
fixed cyclic zigzag. This is the off-diagonal reading of
\citet[B.3, condition~(4), p.~375]{AKR}, consistent with their
categorical relation on p.~372. Keeping the diagonal here would make
even the identity into a loop.

\begin{lemma}[Two lists]\label{lem-akr-lists}
Let \(f_1,f_2:E\to X\) be injections whose longest moving point walk
has length \(L\geq1\). Put \(t=f_2 f_1^{-1}\) as a partial bijection,
including its fixed points. There is a quasi-filter by injections
\(\alpha_i:X\to Z\) of length \(4L-1\) such that for each \(i,j\)
there is an integer \(z_{ij}\) with
\begin{equation}\label{eq-akr-single-power}
 \alpha_i(x)=\alpha_j(y)\ \Longrightarrow\ y=t^{z_{ij}}(x).
\end{equation}
This includes definedness of the power. We take \(t^0\) on all of
\(X\) and use the partial inverse for negative powers.
\end{lemma}
\begin{proof}
We use the path decomposition of \citet[B.4, pp.~375--377]{AKR}
and seek their single-displacement property (9) on p.~379.
Each moving component of \(t\) is a finite path, since in-degree
and out-degree are at most one and walks are bounded. Label its
vertices \(0,\ldots,m\), in the direction of \(t\), with \(m\leq L\).
The remaining points are fixed images or unused points.

Take two common lists \(P,Q\), each of length \(L\), and private
lists \(U,V\) of lengths \(L,L-1\), respectively. All symbols in
these four lists are distinct. Use the two concatenations
\[
                             P\,U\,Q,\qquad P\,V\,Q .
\]
Read all consecutive windows of length \(L+1\) in the first list
from left to right and then all such windows in the second from
right to left. There are \(2L\) windows followed by \(2L-1\).
For each path take its own copy of the symbols. On that path the map
\(\alpha_i\) sends vertex \(a\) to the symbol in position \(a\)
of window \(i\), numbering from zero. Map fixed images to themselves
and unused points to separate copies indexed by \(i\), taking the
disjoint union of these sets as target.

All the maps are injective. A forward step identifies positions
\(1,\ldots,L\) with the next \(0,\ldots,L-1\), giving
\(\alpha_i f_2=\alpha_{i+1}f_1\). A backward step gives the reverse
choice of indices. At the final block \(Q\) use \(f_2\) on both
sides, and at \(P\) use \(f_1\) on both sides. These identities
also hold on the shorter paths. The sum in \eqref{eq-akr-cycle} is
\((2L-1)-(2L-2)=1\).

Within either list, common symbols differ in position by a fixed
translation. Between lists, a common symbol must belong to \(P\)
or \(Q\). A window of the first list cannot meet both blocks,
since \(L\) private symbols separate them. Thus the position
difference is again constant, independently of the path. The two
positions lie on that path, so all intervening steps exist.
Every power fixes a fixed image. Unused points overlap only when
\(i=j\), when we take \(z_{ii}=0\).
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{thm-col-AKR-uniform} and the upper bound in Theorem~\ref{thm-akr-lengths}]
For empty \(D\) take a one-object category with just its identity.
Otherwise use the sum of the covariant representables
\[
                U(X)=\coprod_{A\in\operatorname{Ob}D} D(A,X).
\]
Keep distinct object tags. Monicity makes all maps injections, and
evaluation at identities detects arrows. The point relation for any
cyclic zigzag is exactly the disjoint union of the \(R_\Delta(A,X)\).
Consequently the uniform hypothesis gives the point condition, with
exactly the original moving lengths. We use only the arrows of \(D\)
in this concrete representation.

We apply the extension method of \citet[B.7--B.9, pp.~380--384]{AKR}
with Lemma~\ref{lem-akr-lists} in place of their formulas in B.5.
Here is the transport argument for adjoining all the targets in
one round. For each unequal parallel pair take its own fresh tagged
target and the arrows of the lemma. For each pair of objects take a
fresh tagged disjoint union with the two inclusions. Close under
composition. All new objects are sinks, with no outgoing arrows
except identities. A nonidentity into a new object is one of the
specified injections preceded by an old arrow.

Consider a cycle based at an old object. Write all legs as composites
of the indicated arrows, using partial inverses on backward legs.
Each visit to a new target, ignoring identities, enters by an injection
and leaves by the partial inverse of another. For a disjoint union
the resulting transport is empty or the identity. For a quasi-filter
it is a restriction of the old transport \(t^{z_{ij}}\) by
\eqref{eq-akr-single-power}. Replacing all visits this way expresses
the cycle's transport as a restriction of a fixed old cyclic
transport, unless it is empty. A sequence of arrows and formal
backward arrows can always be written as spans by inserting identities.
Thus moving walks are bounded.

If based at a new object, a nonconstant cycle visits an old object.
Split it there, with transports \(u\) out and \(v\) back. A walk
of length \(h\geq1\) for \(vu\) gives a walk of length \(h-1\)
for \(uv\) by applying \(u\) to the first \(h\) vertices.
Injectivity preserves each change. This proves the point condition
after the round.

Repeat for countably many rounds and take the union. Every required
pair occurs at some finite stage, so the union is quasi-filtered.
Equal arrows already have a one-link cycle. No step adds an arrow
between old objects. This gives a full embedding, with the asserted
simultaneous bounds already in the first round. Each round adds a
set of arrows. Moreover, each new target has finitely many specified
injections, so finite morphism sets between any two objects stay
finite, also in the union.
\end{proof}

\section{Finite examples attaining both bounds}\label{sec-akr-extrema}

\subsection{The shorter cycle}

Write \([a]=\{1,\ldots,a\}\). Take the full subcategory of finite
linear orders and increasing injections on \([1],[L],[L+1],[2L+1]\),
ignoring duplicates. Every point transport is an increasing partial
bijection on a finite order. These satisfy the point condition,
since a moving walk is strictly monotone. For the categorical
criterion, evaluate any walk on a coordinate where its first arrow
changes. That coordinate continues moving by strict monotonicity.
This gives a uniform bound by the size of the target order.

Take \(f_1,f_2:[L]\to[L+1]\), \(f_1(t)=t,\ f_2(t)=t+1\).
Source \([1]\) realizes length \(L\), and evaluation on any coordinate
bounds every walk by \(L\). Read the length-\((L+1)\) windows of
\([2L+1]\) forwards and then those of the list omitting \(L+1\)
backwards. As in Lemma~\ref{lem-akr-lists}, their first and last
\(L\)-blocks agree, giving a signed cycle of \((L+1)+L=2L+1\)
arrows already in this category. It survives the full embedding of
Theorem~\ref{thm-col-AKR-uniform}. The lower endpoint follows from
Lemma~\ref{lem-akr-one-turn}.

Here the \(L\)-tuples at the ends of the windows are vertices of
the classical shift graph of Erd\H{o}s and Hajnal
\citep[Theorems~6--7, pp.~117--119]{EH64}. Their odd-circuit
bound concerns that graph. The one-turn argument applies to
arbitrary monic targets, where there need be no order on the images.

\subsection{Why the longer cycle can be necessary}

A short cycle forces two overlaps at fixed positions on every path
of maximum length. We first locate these positions using only
the choice of indices in the cycle.

\begin{lemma}[Two forced overlaps]\label{lem-akr-two-cuts}
Suppose \eqref{eq-akr-cycle} holds in a mono-category, the pair
has a moving walk of length \(L\geq1\), and \(q<4L-1\).
There are two cycle arrows \(\alpha,\beta\) such that
\[
                  \alpha r_0=\beta r_0,\qquad
                  \alpha r_{L-1}=\beta r_L
\]
for \emph{every} moving walk \(r_0,\ldots,r_L\) for this pair,
regardless of its source.
\end{lemma}
\begin{proof}
We will cut one turn into a low block and a high block,
each narrow enough for \eqref{eq-akr-transport}. The two cuts
will prescribe the endpoint indices.

Put \(z_i=-e_i\) with \(e_i,d_i\) as in the proof of
Lemma~\ref{lem-akr-one-turn}. Extend the sequences in both directions.
We may translate \(z_i,d_i\) by the same integer, translating the
parameter \(s\) by that integer as well. Thus
\[
 d_i=z_i+a_i-1,\qquad z_i=d_{i-1}+1-b_{i-1},\qquad
 z_{i+q}=z_i+1,\qquad d_{i+q}=d_i+1 .
\]
At a nonzero step from \(d_{i-1}\) to \(d_i\) we have
\(z_i=\min(d_{i-1},d_i)\). On a block of links \(i=u,\ldots,v-1\),
formula \eqref{eq-akr-transport} gives
\begin{equation}\label{eq-akr-block}
 \alpha_u r_{s-z_u}=\alpha_v r_{s-z_v}
 \quad\text{whenever}\quad
              d_i\leq s\leq d_i+L-1
              \quad(u\leq i<v).
\end{equation}

Let \(M\) be the largest rise \(d_j-d_i\) over \(0\leq j-i\leq q\).
Rotate and translate so that \(d_0=0\) and \(d_b=M\), using the first
such \(b\) in this turn. Then
\[
 0\leq d_i\leq M\quad(0\leq i\leq b),\qquad
 1\leq d_i\leq M\quad(b\leq i\leq q).
\]
Indeed, a negative value before \(b\) would rise too far by \(b\), and
a value below \(1\) after \(b\) would rise too far by \(b+q\).
The \(q\) values starting at \(b\) therefore lie in \([1,M]\),
since the earlier values are at most \(M-1\) and gain one on
wrapping around. If \(M\leq L\), then \(s=M\) in \eqref{eq-akr-block}
would follow a whole turn, contradicting monicity as before.

Write \(D\) for the number of negative steps in one turn. Since there
are \(D+1\) positive steps and \(q<4L-1\), we have
\[
                    L+1\leq M\leq D+1\leq 2L-1.
\]
For each integer \(m\) from \(M-L\) to \(L-1\) there is an upward
crossing \(m\to m+1\) on the first arc from \(0\) to \(b\), and
a downward crossing \(m+2\to m+1\) on the second from \(b\) to \(q\).
A repeated upward crossing requires a downward crossing of the
same step on the first arc. A repeated downward crossing requires
an upward crossing of its step on the second arc. Distinct bad
levels require distinct such steps. The number of downward steps
on the first arc plus upward steps on the second is \(D-(M-1)\),
since the second arc descends by \(M-1\) overall. Thus at most
\(2L-1-M\) of the \(2L-M\) choices are bad.

For a remaining choice let \(i,j\) be the indices immediately after
the unique upward and downward crossings, respectively. Then
\(z_i=m,\ z_j=m+1,\ z_{i+q}=m+1\). Uniqueness gives
\[
 m+1\leq d_t\leq M\quad(i\leq t<j),\qquad
 1\leq d_t\leq m+1\quad(j\leq t<i+q).
\]
In \eqref{eq-akr-block} take \(s=m+L\) on the first block and
\(s=m+1\) on the second. These choices work because
\(M\leq m+L\) and \(m\leq L-1\), respectively.
This gives the assertions with \(\alpha=\alpha_j,\ \beta=\alpha_i\).
\end{proof}

\begin{proposition}[Three objects]\label{prop-akr-three}
For every \(L\geq1\) there is a finite mono-category on three objects
satisfying the uniform criterion with a pair of moving length \(L\)
whose image under any faithful functor to a quasi-filtered mono-category
requires at least \(4L-1\) links. For \(L\geq2\) the number of objects
is minimal.
\end{proposition}
\begin{proof}
We arrange two length-\(L\) paths so that a shift by one links the
last edge of the even path to the first vertex of the odd path.
A short quasi-filter would turn this shift into a directed two-cycle.

Use three objects \(A,E,X\). The nonidentity arrows are
\[
 \begin{array}{ll}
 A\to X & r_t\quad(0\leq t<4L),\\
 A\to E & p_t\quad(t\in I),\\
 E\to X & f_1,\ k,\ f_2 ,
 \end{array}
 \qquad
 I=\{2j:0\leq j<L\}\ \cup\
   \{2L-1+2j:0\leq j<L\}.
\]
Define composition by
\[
          f_1p_t=r_t,\qquad kp_t=r_{t+1},\qquad f_2p_t=r_{t+2}.
\]
There are no composable triples of nonidentity arrows and all
postcomposition maps are injective. Any transport through \(A\)
factors through a set of size at most one. For the other zigzags
and source \(A\), transport is a partial translation on finite
sets of integers, hence has no moving cycle. For source \(E\),
passage through \(E\) factors through a singleton, and a zigzag
using only \(X\) acts identically. Source \(X\) is immediate.
Finiteness gives the uniform criterion.

The moving graph for \((f_1,f_2)\) at source \(A\) has two paths
with successive indices
\[
             0,2,\ldots,2L,\qquad
             2L-1,2L+1,\ldots,4L-1 .
\]
At the other sources there is at most one moving edge. Thus the
length is \(L\). Work in the target of a faithful functor as in the
statement, keeping the arrow names. A shorter quasi-filter would
give \(\alpha,\beta\) by Lemma~\ref{lem-akr-two-cuts}. Use the first
overlap on the odd path and the second on the even path. This yields
\[
 \begin{aligned}
 \alpha f_1p_{2L-1}&=\alpha r_{2L-1}=\beta r_{2L-1}=\beta k p_{2L-2},\\
 \alpha f_1p_{2L-2}&=\alpha r_{2L-2}=\beta r_{2L}=\beta k p_{2L-1}.
 \end{aligned}
\]
The left sides are distinct by faithfulness and monicity. They form
a directed two-cycle for \((\alpha f_1,\beta k)\).
Repeating it contradicts Lemma~\ref{lem-akr-one-turn}, since that
pair also has a quasi-filter.

Finally, the criterion excludes any nonidentity endomorphism \(g\).
Its successive powers give an arbitrarily long walk for
\((1,g)\), since \(g^j=g^{j+1}\) would imply \(g=1\) by cancellation.
With at most two objects, distinct parallel arrows must therefore
run between different objects, with no arrow back. Only the identity
of their domain can enter that domain. Their moving walks thus have
length at most one. This proves minimality and completes
Theorem~\ref{thm-akr-lengths}.
\end{proof}

There must also be at least three arrows \(E\to X\) for the
upper extreme on three objects when \(L\geq2\).
Indeed the source \(A\) of a longest walk is necessarily distinct
from \(E,X\), and there are no nonidentity arrows back along
\(A\to E\to X\). Otherwise two objects would be isomorphic, reducing
to the two-object case. If \(f_1,f_2\) are the only arrows
\(E\to X\), the functor \(D(A,-)\) is faithful: the two maps differ
on a step of the walk, and evaluation at the identity separates
all maps out of \(A\). Order \(D(A,X)\) by concatenating the
moving paths in their forward order and the remaining singleton
components. Order \(D(A,E)\) by \(f_1\); then \(f_2\) is increasing
as well. Take a fresh target, using on each path the first positions
of the short windows from the beginning of this section. Use one
common image per singleton and concatenate all target components in
the chosen order. This gives \(2L+1\) increasing injections with
the required equalities, also on shorter paths. Adjoin them as
arrows to a new sink and close under composition. The old category
is full. Even with infinitely many components the point criterion
holds: a transport through \(A\) factors through a singleton;
all others preserve a component in which there are at most
\(2L+1\) positions at each object. Every moving coordinate travels
strictly monotonically there. Evaluating at a changed coordinate
therefore gives the required uniform bound. The resulting full
embedding thus has the shorter witness, as claimed.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the main text and proofs. GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra, revised the attribution and scope wording in Section~2. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}